\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,amscd}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Reduction detects containment up to a multiple in an abelian subvariety of a semiabelian variety},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rat}{_{\Q_\ell}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Reduction detects containment up to a multiple in an abelian subvariety of a semiabelian variety}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}

\begin{document}
\maketitle
\begin{abstract}
Let \(E\) be an extension of an abelian scheme by a torus over an integral
scheme of finite type dominant over \(\Spec\Z\).
For a section \(\omega\), take the order of its reduction modulo the
largest abelian subvariety of each closed fibre.
Either a fixed positive multiple of \(\omega\) lies generically in an
abelian subvariety, or the valuations of these orders at any finite
set of primes take every sufficiently large tuple of values on a set
of positive natural density. Every tuple has a density.
In particular, if at almost every closed point the section lies in a
connected subgroup proper over the residue field, some positive
multiple lies generically in an abelian subvariety.
For smooth commutative groups of finite type with connected fibres
and generic abelian quotient of dimension at most one, the same
conclusion holds if local containment holds throughout a dense open.
\end{abstract}

\section{The subgroup question}

Suppose that in each closed fibre over a dense open, a section of a
semiabelian scheme lies in a connected subgroup proper over the
residue field. Must some positive multiple lie in a connected subgroup
proper over the function field?
This is the semiabelian case of the properness question in
Grothendieck's notes \cite[leaves 196 and 195, part (d)]{G},
in the reduction described by Hua \cite[Part II, Conjecture 7,
pp.~461--462, especially p.~462]{Hua}. We use Grothendieck's
\(S,E,\omega,s,\eta\). Properness here is over the residue field.
The multiple in the conclusion allows the generic subgroup containing
\(\omega(\eta)\) itself to be disconnected. Indeed one can kill its
finite component group, or conversely take the finite union of the
translates of the connected subgroup by integer multiples of the point.
The question concerns one step in the notes on \(p\)-curvature.
The converse from vanishing \(p\)-curvature to finite monodromy is
outside our result.

Let \(S\) be integral, of finite type and dominant over \(\Spec\Z\),
with generic point \(\eta\) and function field \(F\). Fix
\[
  0\longrightarrow T\longrightarrow E\xrightarrow{\pi} A
       \longrightarrow 0,\qquad \omega\in E(S),
\]
with \(T\) a torus and \(A\) an abelian scheme.
Write \(B\subset E_\eta\) and \(H_s\subset E_s\) for the largest
abelian subvarieties, where \(s\) runs over closed points of \(S\).
Over either field, take an abelian subvariety of largest dimension over
the algebraic closure. Sums of abelian subvarieties are abelian, so this
one is unique and descends. Over the perfect fields in question the
reduction of a proper connected subgroup scheme is an abelian variety
with the same rational points. Put
\[
  d_s=\ord\bigl(\omega(s)\bmod H_s(k(s))\bigr)
     \quad\text{in } E_s(k(s))/H_s(k(s)).
\]
Density is natural density among closed points ordered by \(\#k(s)\).

\begin{theorem}\label{main}
Let \(\mathcal L\) be a nonempty finite set of rational primes.
For any nonnegative integers \(a_\ell\) the set
\begin{equation}\label{values}
  \{s\mid v_\ell(d_s)=a_\ell\text{ for every }\ell\in\mathcal L\}
\end{equation}
has a density. If \(\omega(\eta)\) has infinite order modulo \(B(F)\),
this density is positive whenever all \(a_\ell\) exceed a bound depending
on \(E,\omega,\mathcal L\). Otherwise there is an \(m>0\) such that
\(d_s\mid m\) on a dense open.
\end{theorem}

In the last case, spread out \(B\) and the membership
\([m]\omega(\eta)\in B(F)\) over an open. In the infinite-order case
each prescribed integer divides \(d_s\) on a set of positive density,
by taking sufficiently large valuations at its prime factors.
This proves the asserted answer even if the hypothesis \(d_s=1\)
holds only on a set of density one.

On \(T\times A\) over a number field, \(d_s\) measures the toric
coordinate. For a nontorsion coordinate the exact thresholds are the
valuations of the number of components of the Zariski closure of its
cyclic group \cite[Corollary 19, p.~11]{Per}. For a nontorsion point on
a semiabelian variety over a number field, Perucca proves divisibility
by any positive integer on a set of positive Dirichlet density for the
order \emph{before} quotienting \cite[Corollary 4.4]{Per0}.
Here \(H_s\) can be much larger than the
specialization of \(B\).
For instance, take \(A_\eta\) elliptic and \(T=\Gm\), with nontorsion
extension class \(q\in A^\vee(F)\). A nonzero abelian subvariety would
split the extension after pullback by an isogeny, forcing \(q\) to be
torsion. Yet in every closed fibre \(q_s\) is torsion and \(H_s\)
maps isogenously onto \(A_s\).

There is also a difficulty with the division points of \(\omega\).
For deficient points, division can already take place over the torsion
field of \(E\), as in the work of Jacquinot and Ribet
\cite{JR} and Jossen \cite[\S8, pp.~32--33]{Jos}.
For certain translates of Ribet points, Nguyen-Dang's preprint
\cite[Propositions 3.18 and 3.20, pp.~23--24]{ND} computes the order
in the whole reduced group by a Weil pairing when the skew map is an
isomorphism. We use no such formula. Our proof projects the Kummer
cocycle onto a torus \emph{after} reduction. Tracking the integral
image of the projection accounts for the isogeny \(H_s\to A_s\).
When the class of the extension remains nontorsion on the abelian
subvariety generated by a multiple of the projected point, a commutator
or a quadratic expression in two Kummer cocycles produces the large
valuations. The other case reduces to a torus point in the same extension.

\smallskip
\noindent\textit{Acknowledgements.} We thank Michel Hua for identifying the subgroup step in Grothendieck's argument \cite[Conjecture~7, pp.~461--462]{Hua}.
Gemini 4 Neon proposed toric translations, a quadratic test and applications to groups with a vector part in the \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{original note}, \S\S5--6.
GPT-6.3 Astra developed the density theorem for exact valuations and the projection, lattice and specialization arguments.
No human has checked the proofs.

\section{The quotient in a closed fibre}

Fix \(\ell\). We may shrink \(S\) to a normal affine open with
\(\ell\) invertible. This discards a set of density zero
\cite[Chapter 9, \S9.2, pp.~135--136]{Serre}.
Write \(L=T_\ell T\), \(M=T_\ell A\) for the covariant Tate modules
at a geometric generic point. For a lattice \(N\) let
\(N\rat=N\otimes_{\Z_\ell}\Q_\ell\).
Split \(T_\ell E=L\oplus M\) as \(\Z_\ell\)-modules and choose compatible
\(\ell\)-power division points of \(\omega(\eta)\).
The action of \(\Gal(\overline F/F)\), augmented by the differences
between each conjugate of the chosen division points and the original
points, has matrices
\begin{equation}\label{mat}
 g=\begin{pmatrix}
 R_g&C_g&b_g\\
 0&D_g&v_g\\
 0&0&1
 \end{pmatrix}.
\end{equation}
Here \(R_g\) acts on \(L\) by the cyclotomic character \(\chi(g)\)
times the finite action on cocharacters, \(D_g\) acts on \(M\), and
\(v_g\) is the Kummer cocycle of \(P=\pi\omega(\eta)\).
The torsion and division covers are finite \'etale, so the representation
factors through \(\pi_1(S)\). At a closed point take an arithmetic
Frobenius representative via a path from the geometric generic point.

Call \(g\) regular for the following calculation if \(R_g\) and \(D_g\)
have disjoint spectra and \(1\) is not an eigenvalue of \(R_g\).
Every such Frobenius is regular. Its eigenvalues on \(L\) have complex
absolute value \(\#k(s)\), those on \(M\) have absolute value
\(\sqrt{\#k(s)}\) by Weil's theorem
\cite[Theorem 19.1 and proof, pp.~40--42]{Milne}.
Disjointness alone gives a unique rational map
\(X_g\colon M\rat\to L\rat\) satisfying
\[
    R_gX_g-X_gD_g=C_g.
\]
Indeed the operator on the left has eigenvalues the pairwise differences,
by triangularizing over \(\overline{\Q}_\ell\).
The unique \(g\)-equivariant retraction onto \(L\rat\) is therefore
\[
 p_g(u,w)=u+X_gw,\qquad
 \Lambda_g=p_g(L\oplus M)=L+X_g M,\qquad y_g=b_g+X_gv_g .
\]
For regular \(g\), put
\begin{equation}\label{test}
 e_\ell(g)=\min\{a\ge 0\mid \ell^a y_g\in (R_g-1)\Lambda_g\}.
\end{equation}
The minimum exists because \(\Lambda_g\) is a stable lattice on which
\(R_g-1\) is injective with finite cokernel.

\begin{lemma}\label{projection}
At Frobenius over \(s\), one has \(e_\ell(g)=v_\ell(d_s)\).
On the regular set \(e_\ell\) is locally constant, independent of the
choices and invariant under conjugacy.
\end{lemma}

\begin{proof}
Over an algebraic closure of \(k(s)\) split the torus. By the
Barsotti--Weil formula \cite[Proposition 11.3, p.~18]{Milne}, the
coordinate extensions correspond to points of \(A_s^\vee\).
For the relative statement with multiplicative-type coefficients see
also \cite[Theorem 5.66, p.~340]{Book}, following Grothendieck.
Each point is defined over a finite field and hence torsion. Pullback by a common
multiplication splits the extension. The resulting map \(A_s\to E_s\)
over that multiplication has image of dimension \(\dim A_s\).
No abelian subvariety can have larger dimension, since its intersection
with the torus is finite. Thus \(H_s\to A_s\) is an isogeny, and
so is \(T_s\to U_s=E_s/H_s\). In particular \(U_s\) is a torus.

Use the inverse of this last isogeny on rational Tate modules to identify
\(V_\ell U_s\) with \(L\rat\), where \(V_\ell=T_\ell\otimes\Q_\ell\).
The rational quotient map is now \(p_g\) by uniqueness.
Figure~\ref{diagram} records also its integral image.
\begin{figure}[ht]
\centering
\[
\begin{CD}
0 @>>> T_\ell H_s @>>> T_\ell E_s @>>> T_\ell U_s @>>> 0\\
@. @VV{\simeq}V @VV{\simeq}V @VV{\simeq}V @.\\
0 @>>> \ker(p_g)\cap(L\oplus M) @>>> L\oplus M @>{p_g}>> \Lambda_g @>>> 0
\end{CD}
\]
\caption{The Frobenius projection in Lemma~\ref{projection}.
The map from \(T_\ell T_s\) into the rightmost lattice is
\(L\hookrightarrow \Lambda_g\). Its index equals the \(\ell\)-part of
the degree of the isogeny \(T_s\to U_s\), as seen on
\(\ell\)-power torsion.}
\label{diagram}
\end{figure}
Exactness on integral Tate modules follows by lifting torsion points
and correcting the lifts using divisibility of \(H_s(\overline{k(s)})\),
then taking inverse limits of finite groups.

The image of \(\omega(s)\) in \(U_s(k(s))\) has order \(d_s\).
For each \(n\), a rational \(\ell^n\)-division point of its
\(\ell^a\)-multiple exists precisely when Frobenius fixes a lift, that is,
\(\ell^a y_g\in (R_g-1)\Lambda_g+\ell^n\Lambda_g\).
Taking all \(n\) gives \eqref{test}, since the image lattice is closed
and an element of a finite group is infinitely \(\ell\)-divisible
exactly when its order is prime to \(\ell\).

The projection is intrinsic on the rational module. Changing the
division points adds an element of \((R_g-1)\Lambda_g\) to \(y_g\).
Conjugation transports the retraction by the linear action and the
cocycle by the same action up to a coboundary. This proves invariance.
The maps \(X_g\) vary continuously where defined, so \(\Lambda_g\)
is locally constant since it contains \(L\). The image lattice under
\(R_g-1\) is locally constant too, by openness of the automorphism group
of a lattice in the rational general linear group. The class of \(y_g\)
in the finite quotient is then locally constant.
\end{proof}

\section{Density and simultaneous conditions}

We need two consequences of the existence of homotheties.
The first controls the exceptional set in Lemma~\ref{projection}. The
second will let the toric action approach the identity while the
abelian action stays away from eigenvalue \(1\).

\begin{lemma}\label{scalars}
Over any finite extension of \(F\) splitting \(T\), the joint image
on \(M\) and \(\Z_\ell(1)\) contains
\[
  (cI,c^2)\quad\text{for all }c\in 1+\ell^b\Z_\ell
     \text{ with }b\text{ sufficiently large}.
\]
It also contains \((D,1)\) with \(D-1\) invertible over \(\Q_\ell\).
\end{lemma}

\begin{proof}
Use a normal open model of the extension field on which \(A\) spreads
out. Take a closed point of its characteristic-zero fibre, with residue
field a number field \(K\). The image for the abelian variety over \(K\)
and the cyclotomic character is contained, up to conjugacy, in the
generic image. Indeed the representations come from the fundamental
group of this model and its generic Galois group maps onto that group.
For \(A\ne 0\), Bogomolov's homothety theorem
\cite[\S2, Theorem 3, p.~62]{Bog} puts the scalar matrices in the
Lie algebra of the image over \(K\). Exponentiating near zero gives
all sufficiently small scalar perturbations of the identity. A polarization over
\(K\) and the Weil pairing force the multiplier \(c^2\).
For \(A=0\) the cyclotomic image is open and we may use the identity
for the second assertion.

Assume \(a=\dim A>0\). Choose an auxiliary prime \(r>2a+1\).
Take a good prime of \(K\) of norm a rational prime \(p\ne r,\ell\)
which splits completely at level \(r\), including \(\mu_r\).
For instance, take \(p\) split completely in the normal closure over
\(\Q\) of that finite torsion field, by Chebotarev.
For the Frobenius matrix \(D_0\) on \(M\), its characteristic polynomial
lies in \(\Z[X]\) and is \((X-1)^{2a}\) modulo \(r\), by independence of
the Tate module prime \cite[Proposition 12.9 and \S19]{Milne}.
No root \(\alpha\) can have \(\alpha^2/p\) a root of unity.
Indeed this root of unity would reduce to \(1\) at a place over \(r\),
so its order would be a power of \(r\). Its degree is at most \(2a<r-1\),
forcing \(\alpha^2=p\). Both opposite square roots of \(p\) would
then occur by rationality and would both reduce to \(1\), impossible.
Choose \(n>0\) with \(p^{-n}\in1+\ell^b\Z_\ell\).
Combining \(D_0^{2n}\) with the scalar \(p^{-n}\) gives
\(D=p^{-n}D_0^{2n}\) with multiplier \(1\) and no eigenvalue \(1\).
\end{proof}

Consider the simultaneous compact image \(\Gamma\) in the matrix groups
\eqref{mat} for \(\ell\in\mathcal L\), with normalized Haar measure.
For each \(\ell\) the nonregular set has measure zero.
Indeed the image on the two diagonal blocks contains the subgroup
\((c^2 I,c I)\) by Lemma~\ref{scalars}. On each coset only finitely many
values of \(c\) can cause a coincidence of eigenvalues or a toric
eigenvalue \(1\). Averaging over this subgroup proves the claim when
\(T\ne 0\), and for \(T=0\) all elements are regular.

By Lemma~\ref{projection}, each simultaneous value condition on the
regular locus is conjugacy invariant and has boundary of measure zero.
Thus its measure is the density in \eqref{values}. Indeed approximate
from inside and outside by unions of classes in finite quotients,
using the congruence kernels at all \(\ell\in\mathcal L\). The difference
of their measures tends to zero by the boundary assertion, and
Chebotarev gives the density at each finite level
\cite[Theorem 9.11 and Corollary 9.12, p.~137]{Serre}.
This use of fixed points on division covers follows the method of
Jones and Rouse \cite[Theorem 3.2, pp.~9--11]{Jones}.
For the Haar measure of a Kummer condition on the original group
compare Lombardo--Perucca \cite[Theorem 5, p.~3]{LP} and
Bruin--Perucca \cite[Theorem 7, p.~5]{BP}. Here the projected lattice
varies with Frobenius and no maximal growth hypothesis on division
fields is needed.

\paragraph{Reductions for positivity.}
We can pass to a finite extension of \(F\), spread out as a connected
finite \'etale cover of a smaller normal open. The orders \(d_s\) do
not change at points above \(s\), by geometric maximality of \(H_s\).
Positive density upstairs implies positive lower density downstairs,
since norms do not decrease, the fibres have bounded size, and the
total point counts have the same leading term
\cite[Corollary 9.2, p.~133]{Serre}. The density downstairs already
exists. We may thus split the torus. We write
\(T=\Gm^t\) and \(R_g=\chi(g)I\).

Assume from now on that \(\omega(\eta)\) has infinite order modulo
\(B(F)\), so \(t>0\). Let \(J\subset A_\eta\) be the identity component
of the Zariski closure of \(\Z P\), the smallest abelian subvariety
containing a positive multiple of \(P\).
Let \(q_1,\ldots,q_t\in A^\vee(F)\) be the extension classes attached to
the coordinate characters of \(T\).
If all \(q_i|_J\in J^\vee(F)\) are torsion, choose \(m>0\) annihilating
them and \(n>0\) with \([n]P\in J(F)\).
Pullback along \([m]\colon J\to J\) gives a splitting over \(J\),
hence a homomorphism \(f\colon J\to E_\eta\) over this multiplication.
Replace \(\omega(\eta)\) by
\[
    [mn]\omega(\eta)-f([n]P)\in T(F).
\]
It has infinite order since \(f(J)\subset B\). Spread out over an open.
The new orders are \(d_s/\gcd(d_s,mn)\) because the correction belongs
to \(H_s\). Large positive valuations for these orders give the same
assertion for \(d_s\) with shifts \(v_\ell(mn)\).
Thus we have either a nontorsion torus point or an index \(i\) with
\(q_i|_J\) nontorsion. Keep the notation \(\omega\) for the section
now under consideration.

Pass once more to a finite extension making all the matrices
\eqref{mat} trivial modulo their respective primes \(\ell\in\mathcal L\).
The simultaneous image is now the product of its projections, since
each projection is pro-\(\ell\). Indeed in any product of finite
quotients the image order is divisible by the orders of its projections,
which are pairwise coprime. Take inverse limits.
It therefore suffices to realize each sufficiently large value
of \(e_\ell\) by a regular matrix in the individual image. Local
constancy then gives an open subset of positive measure for every
simultaneous tuple.

\section{Two ways to produce a large valuation}

Fix \(\ell\) over the resulting field, again denoted by \(F\).
For split \(T\) the retraction and the class in \eqref{test} take the form
\begin{equation}\label{splitformula}
   X_g=C_g(\chi(g)I-D_g)^{-1},\qquad
   y_g=b_g+C_g(\chi(g)I-D_g)^{-1}v_g .
\end{equation}
We will find either an element with \(\chi(g)=1\) for which \(y_g\)
is defined and nonzero, or an element acting trivially on both diagonal
blocks for which \(C_gv_g\ne0\). In the second case the inverse in
\eqref{splitformula} has a pole as we approach the element by varying
a scalar. We will clear the pole in both the vector and its lattice.

\begin{lemma}\label{two}
At least one of the following holds in the image.
\begin{enumerate}
\item There is a \(g\) with \(\chi(g)=1\), \(\det(1-D_g)\ne0\)
and \(y_g\ne0\).
\item There is a \(\tau\) with \(\chi(\tau)=1\), \(D_\tau=I\)
and \(C_\tau v_\tau\ne0\).
\end{enumerate}
\end{lemma}

\begin{proof}
Take \(g_0\) with the first two properties of (1) by
Lemma~\ref{scalars}.

\emph{Torus points.}
Choose the division points in \(T\), so that \(v=0\) and \(y=b\).
The Kummer cocycle \(b\) is nonzero on \(\ker\chi\).
Otherwise it factors through the abelian image of \(\chi\).
For a scalar \(u\ne1\) in that image, commuting \(u\) with any other
element shows that \((u-1)b\) is a coboundary. The same holds for
\(\ell^{v_\ell(u-1)}b\). Reducing this coboundary modulo every
\(\ell^j\) gives a fixed positive multiple of \(\omega(\eta)\)
divisible by all \(\ell^j\) in \(T(F)\).

To see why this is impossible, take a nontorsion coordinate.
An element of \(F^\times\) divisible by all \(\ell^j\) has zero
divisor on a normal projective model of \(F\) over its number field of
constants, hence belongs to that field. Its roots also belong there,
since the constants are algebraically closed in \(F\).
All finite valuations vanish, including those of the roots, and
finite generation of the unit group forces torsion.

Take \(\sigma\in\ker\chi\) with \(b_\sigma\ne0\).
Raising it to a positive power lets \(D_\sigma\) be as close to \(I\)
as needed while keeping \(b_\sigma\ne0\) by additivity on \(\ker\chi\).
Thus \(1-D_{\sigma g_0}\) can be kept invertible, and at least one of
\(g_0,\sigma g_0\) works in (1).

\emph{A nontorsion restricted extension class.}
Put \(N=\ker(D,\chi)\) in \(\Gal(\overline F/F)\).
The maps \(v\) and \(C\) are additive on \(N\).
We claim that the bilinear expression
\[
                       C_\tau v_\sigma,\qquad \tau,\sigma\in N,
\]
is not identically zero. We give the duality and Kummer arguments
for the claim.

The \(i\)-th row of \(C_\tau\) on \(N\) pairs with the Kummer
homomorphism of \(q_i\) by Weil duality. Here is an explicit sign
convention. At level \(m=\ell^j\), identify a character
\(\lambda\colon A[m]\to\mu_m\) with the dual torsion point obtained
by pushing out the multiplication sequence of \(A\) by \(\lambda\)
\cite[Theorem 11.1 and proof, p.~18]{Milne}.
For this paragraph write \(E_q\) for the extension by one copy of
\(\Gm\) of class \(q=q_i\). Choose \(q'\) with \([m]q'=q\).
All identifications of extensions with the same class are unique as
\(\operatorname{Hom}(A,\Gm)=0\).
The pushout \(E_{q'}\to E_q\) by \([m]\) on \(\Gm\) gives a splitting
over \(A[m]\) by sending an \(m\)-torsion lift of a point to its image.
The lift is immaterial as the pushout kills \(\mu_m\).

By additivity of pushout and Baer sum, changing \(q'\) by \(\lambda\)
changes the splitting by the contribution from \(E_\lambda\).
In additive notation this last extension is
\((A\times\Gm)/\{(z,-\lambda(z))\mid z\in A[m]\}\).
Over \(x\in A[m]\) take \(w\) with \([m]w=x\) and \(u\) with
\([m]u=-\lambda(x)\). The class of \((w,u)\) is killed by \(m\) and
its pushout in \(E_0\) is \((x,-\lambda(x))\).
Hence on \(N\) the row is the negative of the character represented by
\(\tau q'-q'\). Any change of splitting has zero coboundary on \(N\).
Taking compatible division points proves the assertion at the Tate
module level.

Apply the abelian Kummer theorem of Ribet in the finitely generated
field form of Jossen \cite[Theorem 2(3), pp.~3--4, and Theorem 6.2,
p.~25]{Jos} to the single point \((P,q_i)\) of \(A\times A^\vee\).
Explicitly, for \([\Z\to A\times A^\vee]\) sending \(1\) to this
point, the image of the Kummer homomorphism over the field of all
\(\ell\)-power torsion spans the rational Tate module of the smallest abelian subvariety
containing a positive multiple of the point.
The torsion field here is the one fixed by \(N\). Indeed the dual
action is \(\chi D^{-\mathsf t}\), and the pairing on the two Tate
modules recovers \(\chi\). We have \(A\ne0\) in this case.
The projections of that smallest subvariety are \(J\) and the analogous
\(J_i\subset A^\vee\) for \(q_i\), as is seen by taking the closure of
the cyclic group and its identity component.

Thus \(v(N)\) spans \(V_\ell J\) and the Kummer image of \(q_i\)
on \(N\) spans \(V_\ell J_i\). If the expression vanished for every
pair, Weil duality would make \(V_\ell J_i\to V_\ell J^\vee\) zero.
Then \(J_i\to J^\vee\) would be zero, since a homomorphism killing
all \(\ell\)-power torsion vanishes. This contradicts the choice of
\(q_i|_J\) and proves the claim.

If \(C_\tau v_\tau\ne0\) for some \(\tau\), we have (2).
Otherwise expanding \(C_{\tau\sigma}v_{\tau\sigma}=0\) gives
\(C_\sigma v_\tau=-C_\tau v_\sigma\). Choose a pair with nonzero
product. Its commutator \(z=\tau\sigma\tau^{-1}\sigma^{-1}\) has
matrix equal to the identity except for the upper right block
\(2C_\tau v_\sigma\), nonzero also at \(\ell=2\).
The vectors \(y_{zg_0}\) and \(y_{g_0}\) differ by precisely this block.
One is nonzero, giving (1).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Choose \(b\ge2\) large enough for Lemma~\ref{scalars} and let \(h\) be
a lift with \(D_h=cI\), \(\chi(h)=c^2\), where \(c=1+\ell^b\).
For \(j\ge0\) put \(h_j=h^{\ell^j}\), \(z_j=c^{\ell^j}\).
Then
\[
 v_\ell(z_j-1)=b+j,\qquad v_\ell(z_j^2-1)=b+j+v_\ell(2).
\]
These equalities follow by the binomial theorem, including for
\(\ell=2\). The entries of \(h_j\) are polynomials in \(z_j\)
over \(\Q_\ell\) and \(h_j\to I\). Indeed \(h\) is diagonalizable over
\(\Q_\ell\), since the three successive blocks act by the distinct
scalars \(c^2,c,1\), so their three linear factors annihilate \(h\).

For a lattice \(\Lambda\) and \(0\ne y\in\Lambda\), write
\(\nu_\Lambda(y)=\max\{k\mid y\in\ell^k\Lambda\}\).
For regular \(g'\) with \(y_{g'}\ne0\) the split formula gives
\begin{equation}\label{val}
 e_\ell(g')=\max\{0,v_\ell(\chi(g')-1)-\nu_{\Lambda_{g'}}(y_{g'})\}.
\end{equation}
In case (1) of Lemma~\ref{two} take \(g'=g h_j\).
For all sufficiently large \(j\) it is regular, \(\Lambda_{g'}=\Lambda_g\)
and \(y_{g'}\to y_g\ne0\). Thus \(\nu_{\Lambda_{g'}}(y_{g'})\)
is eventually constant, while \(v_\ell(\chi(g')-1)=v_\ell(z_j^2-1)\)
increases by one at each step.

In case (2) put \(g'=\tau h_j\). Write \(z=z_j\) and
\(\delta=z^2-z\). We have \(D_{g'}=zI\), \(\chi(g')=z^2\),
so \(g'\) is regular. Now multiply both the lattice and its vector
in \eqref{splitformula} by \(\delta\), obtaining
\[
 \Lambda(z)=\delta L+C_{g'}M,\qquad
 w(z)=\delta b_{g'}+C_{g'}v_{g'} .
\]
This does not change \(\nu\). The generators of \(\Lambda(z)\) and
the vector \(w(z)\) are polynomial in \(z\), with
\(w(1)=C_\tau v_\tau\ne0\).
In particular \(\nu_{\Lambda(z)}(w(z))\) is bounded as \(j\to\infty\),
since \(w(z)\in\Lambda(z)\subset L\).

To see why it stabilizes, form the matrix of generators
\([\,\delta I\ \ C_{g'}\,]\) in a basis of \(L\).
Let \(m_0\) be the least valuation of its \(t\)-rowed maximal minors
and \(m_1\) the least valuation of determinants formed from \(w(z)\)
and \(t-1\) columns. Then
\[
                    \nu_{\Lambda(z)}(w(z))=m_1-m_0 .
\]
Indeed in a basis of \(\Lambda(z)\) both minima decrease by \(m_0\).
The columns generate that lattice, so by multilinearity the second
minimum in these coordinates is the least valuation of the coordinates
of \(w(z)\). For large \(j\) both minima are finite.
Each nonzero determinant polynomial is a power of \(z-1\) times a
polynomial nonzero at \(1\), so its valuation is eventually affine in
\(b+j\). A minimum of finitely many such functions is eventually affine,
and their bounded difference is eventually constant. Thus \eqref{val}
again takes every sufficiently large integer, as required.
\end{proof}

\section{The reduction for commutative groups}

We give the implication between the two subgroup questions suggested in
\cite[leaf 195]{G} and described in \cite[p.~462]{Hua}. In a smooth
connected commutative group over a perfect field we interpret unipotent
rank zero as having trivial smooth connected unipotent radical, hence
being semiabelian.

\begin{corollary}\label{red}
Let \(E/S\) now be a smooth commutative group scheme of finite type
with connected fibres. Suppose that a section \(\omega\) lies in a
proper connected subgroup over every closed point of a dense open.
Then a positive multiple of \(\omega(\eta)\) lies in an abelian
subvariety if and only if a positive multiple lies in a semiabelian
subgroup of \(E_\eta\).
\end{corollary}

\begin{proof}
Only the implication from semiabelian to abelian needs proof.
By Chevalley's theorem in characteristic zero the quotient of
\(E_\eta\) by its unipotent radical \(V\) is semiabelian. Spread the
quotient map \(\rho\colon E_\eta\to G\) out over an open, with \(G\)
an extension of an abelian scheme by a torus. The image of each reduced
local subgroup under \(\rho_s\) is abelian, so Theorem~\ref{main}
puts a multiple of \(\rho\omega(\eta)\) in an abelian subvariety \(B_G\).
If a multiple of \(\omega(\eta)\) lies in a semiabelian subgroup \(H\),
take a common multiple. The intersection \(H\cap V\) is trivial since
a semiabelian group in characteristic zero has no nontrivial unipotent
subgroup. Thus \(\rho|_H\) identifies \(H\) with a closed subgroup of
\(G\), and \(H\cap\rho^{-1}(B_G)\) is proper. Killing its finite
component group proves the assertion.
\end{proof}

In particular the unipotent-rank-zero assertion, if available for
sections of \(E\), implies the properness assertion, since every
reduced proper connected subgroup in a closed fibre has unipotent
rank zero. The corollary uses the intersection only over \(F\).
No bound on component groups of intersections in the closed fibres
is required.

\subsection*{Two applications to groups with a vector part}

Let \(H\) now denote the largest semiabelian subgroup of \(E_\eta\).
It exists by taking sums, since a quotient of a semiabelian variety
by a closed subgroup is semiabelian. Indeed the image of the torus
is a torus, and the remaining quotient is abelian. Descent applies
as before.
By Chevalley's theorem the quotient has the form
\[
  0\longrightarrow W\longrightarrow E'=E_\eta/H
     \longrightarrow A'\longrightarrow 0
\]
with \(W\) a vector group and \(A'\) an abelian variety. Indeed the
maximal torus is contained in \(H\) and the image of the affine part is
a vector group. Thus \(A'\) is a quotient of the abelian part in
Chevalley's theorem. There is no nonzero abelian subvariety of \(E'\).
Its inverse image would be a larger semiabelian subgroup, since any
connected unipotent subgroup of that inverse image would lie in \(H\).

Write \(\alpha\colon H^0((A')^\vee,\Omega^1)\to W\) for the linear
map classifying this vector extension by pushout from the universal
one, and let \(P'\in A'(F)\) be the projection of \(\omega(\eta)\).
For the universal property and its description by line bundles with
connection due to Messing and Mazur--Messing see
\cite[Appendix B, especially B.2 and B.5, pp.~417--419]{BK}.

\begin{corollary}\label{mixed}
Under the hypotheses of the preceding corollary, some positive multiple
of \(\omega(\eta)\) lies in an abelian subvariety in either of the
following cases.
\begin{enumerate}
\item The map \(\alpha\) is injective. This includes \(\dim A'\le1\).
\item The point \(P'\) is torsion and \(A'\) is geometrically isogenous
to a product of abelian varieties of dimensions at most two.
\end{enumerate}
In either case, if one only assumes local containment in semiabelian
subgroups on a dense open, some positive multiple lies in \(H\).
\end{corollary}

\begin{proof}
By Corollary~\ref{red} it suffices to prove that the image
\(\omega'\) in \(E'\) is torsion under the weaker local assumption.
Spread the data out over a dense open. At every closed \(s\) there,
\(\omega'(s)\) lies in an abelian subvariety of \(E'_s\).
Indeed a map from a semiabelian subgroup to \(E'_s\) kills its torus,
which maps trivially both to \(A'_s\) and to the vector kernel.
In particular \(\omega'(s)\) is divisible by \(p=\operatorname{char} k(s)\)
over \(\overline{k(s)}\).

\emph{The universal extension.}
If \(\dim A'=1\), the classifying map cannot vanish since the
extension would split. Thus it is injective, as it also is when
\(A'=0\). For any injective \(\alpha\), choosing a linear complement
to its image exhibits \(E'\) as a product of the universal extension
and a vector group. The projection of \(\omega'\) to that group is
zero by the local condition and density. Write \(x\) for the remaining
section of the universal extension.

We spell out the specialization argument for this use of
Grothendieck's question (c) \cite[leaf 196]{G}.
The universal extension parametrizes rigidified algebraically trivial
line bundles with integrable connection on \((A')^\vee\), with tensor
product as addition. We need this identification in characteristic zero
and its tensor law on reduction. Take a smooth open model of the base
over \(\Z\) and an abelian scheme model, projective after shrinking.
On its characteristic-zero part use the relative description just cited.
Spread out the universal rigidified line bundle with relative connection
and the isomorphism identifying its pullback by addition with the tensor
product of the two pullbacks. These are data of finite presentation,
so the same tensor law holds after shrinking. On each closed fibre,
geometric \(p\)-divisibility of \(x(s)\) now gives zero \(p\)-curvature.
Indeed in a local frame for a \(p\)-th root, the tensor power of that
frame is horizontal. Vanishing descends from the algebraic closure.

At any closed point of the characteristic-zero base the corresponding
connection over a number field thus has zero \(p\)-curvature at almost
every prime ideal. The point extends over an open of its ring of
integers, where these reductions are pullbacks of the preceding ones.
Bost's theorem \cite[Theorem 2.9, p.~178]{Bost} for \(\Gm\) makes the
connection trivial on a finite \'etale cover. Taking the norm of a
horizontal trivialization gives a horizontal trivialization of the
tensor power indexed by the degree of the cover. Hence \(x\) specializes
to torsion at every such point.

For smooth projective families, Patel, Shankar and Whang
\cite[\S1.3.1 and Theorem 1.8, pp.~3--4]{PSW} show that under
vanishing of almost all \(p\)-curvatures, finite monodromy on one
fibre implies finite monodromy on every fibre. In this universal
extension we give a direct uniform bound on torsion orders on a
Zariski dense set. Fix a closed point \(s\) of the smooth model in characteristic
\(p>2\) and a local \'etale coordinate map to affine space over \(\Z\).
Lift the coordinates of \(s\) to the integers of the unramified
extension of \(\Q_p\) with residue field \(k(s)\), using Teichm\"uller
lifts, which are algebraic over \(\Q\). The lifts can be made Zariski
dense in the affine space by varying each
lift by integer multiples of \(p\). Hensel's lemma lifts \(s\) for each
tuple, and the generic images are number-field points by
quasi-finiteness. They are dense because the coordinate map is
dominant and quasi-finite.

For every such lift, torsion in the integral points of the smooth
universal extension injects under reduction. In formal coordinates the kernel
consists of tuples with minimal valuation \(d\ge1\), together with
zero. Multiplication by a prime other than \(p\) preserves \(d\).
Multiplication by \(p\) raises it to \(d+1\), since the linear term
is \(pI\) and all terms of degrees \(2,\ldots,p-1\) vanish modulo \(p\).
Indeed the reduced multiplication has zero differential everywhere by
translation, so its series in characteristic \(p\) involve only
\(p\)-th powers. Since \(pd>d+1\), no higher term can cancel the
leading one. The cardinality of the group of \(k(s)\)-points
of the special fibre therefore kills \(x\) on this dense set and hence generically.

\emph{Torsion projection.}
Pass to a finite extension and shrink so that the isogeny to or from
the product is defined everywhere. After multiplying \(\omega'\)
we may assume it lies in \(W\). If it is nonzero, shrink so it is
nowhere zero. Each local abelian subvariety containing this point then
has a rational point of order \(p\). It maps to \(A'_s\) with finite
kernel because its intersection with \(W_s\) is proper and affine.
Isogenous abelian varieties over finite fields have equal point counts,
so \(p\mid\#A'_s(k(s))\).

In fact the latter divisibility has density zero for the product.
This gives the surface case of Totaro's nonanomalous prime question
\cite[Conjecture 6.2 and the elliptic case, \S6]{Totaro} over number
fields. We adapt Sawin's finite list of Frobenius equations for
ordinarity \cite[proof of Theorem 2.1, p.~567]{Sawin}.
It suffices to treat a single factor and points of degree one
\cite[Proposition 9.8, p.~136]{Serre}. For a surface over
\(\mathbb F_p\) write the Frobenius polynomial as
\[
 X^4-a_1 X^3+a_2X^2-pa_1X+p^2 .
\]
By the Weil bounds \(|a_1|\le4\sqrt p\), \(|a_2|\le6p\).
Thus for \(p\ge19\) divisibility of the value at \(1\) by \(p\)
forces \(1-a_1+a_2=kp\) for some integer \(|k|\le6\).
On the compact Tate module image, with cyclotomic character \(\chi\),
each equation
\[
 1-\operatorname{tr}(g)+\operatorname{tr}(\wedge^2 g)-k\chi(g)=0
\]
has measure zero. On every coset of the scalar subgroup from
Lemma~\ref{scalars} it is a polynomial in the scalar with constant
term \(1\). For elliptic curves the equation for \(p\ge7\) is simply
\(1-\operatorname{tr}(g)=0\), with the same conclusion.
Finite-level Chebotarev as above proves the density assertion.
This contradicts divisibility throughout the open, proving (2).
\end{proof}

\end{document}